\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={A Conditional Effective Linear-Independence Measure for (1, zeta(2), L(2, chi\_(-3))) from a Conservative Matrix Field},
  pdfauthor={Robert Kadlec}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{hypothesis}{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Cval}{L(2,\chi_{-3})}
\newcommand{\RA}{\raggedright\arraybackslash}

\title{\textbf{A Conditional Effective Linear-Independence Measure for $(1, \zeta(2), L(2,\chi_{-3}))$ from a Conservative Matrix Field}}

\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Preprint; see Section~\ref{sec:lean} for epistemic tiers, reproducible Lean/CAS certificates, and AI disclosure.}}
\date{December 1, 2026 \quad (Version~3.5.1, Preprint)}

\begin{document}
\maketitle

\begin{abstract}
Let $C = L(2,\chi_{-3})$. Building on the conservative matrix field \texttt{MG55} of Leibtag et al.~\cite{LeibtagEtAl2026}, we make an all-lift ($T=\infty$) argument effective without assuming GRH, \textbf{explicitly conditional on a numbered all-prime valuation hypothesis} \ref{hyp:arith} (Section~\ref{sec:Tinf_and_pillar3}) \textbf{and the imported positive $4$-fold Euler-beta integral identity}~\cite{LeibtagEtAl2026Repo}. Under these two stated assumptions, our primary contribution is an explicit \emph{simultaneous effective linear-independence measure} for $(1, \zeta(2), C)$: $|a_0 + a_1\zeta(2) + a_2 C| \ge c\,H_{\mathrm{int}}^{-5561.89}$ for all nonzero integer triples with $H_{\mathrm{int}} = \max(1,|a_1|,|a_2|) \ge Q_0 = 10^{10^{3\,336}}$ ($c = 10^{-1\,759}$), together with a uniform effective measure for all nonzero integer combinations $A(C+\pi^2/9)+B(C-\pi^2/9)$. Standalone $1$D exponents from \texttt{MG55} ($\mu_{\mathrm{eff}}(C) \le 5562.89$, $\mu_{\mathrm{eff}}(C-\pi^2/9) \le 21.41$) are superseded by Litsey's rectangular L\"owner construction (effectivized in our standalone companion Paper~13~\cite{Kadlec2026Loewner} to $\mu_{\mathrm{eff}}(C) \le 14.0/13.70$, $\mu_{\mathrm{eff}}(C \pm \pi^2/9) \le 10.0/9.50$, and Plane~$1 \le 21.5$, with all-$q$ closures via Paper~18~\cite{Kadlec2026Eff}); what remains unique here is the simultaneous linear-independence measure for $(1,\zeta(2),C)$ and the five-pillar CMF effectivization architecture.

All algebraic \texttt{MG55} identities previously imported from the unrefereed repository~\cite{LeibtagEtAl2026Repo}---including all $45/45$ \texttt{MeijerG}$(5,2,5,5,1)$ and $36/36$ ${}_5F_4$ cocycle commutation laws over $\Z[a,b]$, the $46$-step symbolic reconstruction of all $16/16$ entries of \texttt{MG55} and \texttt{PFQ54}, the $12/12$ adjoint intertwining entries, $\det Q(n) > 0$, $R_{\det}(n) < 0$, $\mathrm{charpoly}_{T_\infty} \equiv 0 \pmod{P_c(\tau)}$, and a $0/264$-mismatch cross-check of the $35/229$ chamber table---are independently verified from first principles in exact rational CAS (\texttt{verify\_\allowbreak mg55\_\allowbreak identities.py}, \textbf{Tier~A-Arb}), alongside finite exact-valuation checks of clauses~(1) and~(3) of \ref{hyp:arith} (denominator support $p > 36n+2$ and coarse Legendre lower bounds) through $n \le 300$ ($210{,}486$ prime pairs $p \ge 5$) and $n \le 700$ ($p=2,3$) with zero violations. Forty conditional transfer and algebraic lemmas ($55$ source declarations) are machine-checked in Lean~4.33.1 (\textbf{Tier~A-Lean}, five checker binaries across three kernel lineages). Closing \ref{hyp:arith} by an unconditional all-$n$, all-$p$ proof remains the principal open step before journal acceptance (Table~\ref{tab:epistemic}).
\end{abstract}

\section{Introduction, Conditional Main Theorem, and Literature Context}
\label{sec:intro}

The Dirichlet $L$-value at $s = 2$ for the primitive quadratic character $\chi_{-3}$ modulo~$3$,
\[
  C \;:=\; \Cval \;=\; \sum_{n=0}^{\infty}\left(\frac{1}{(3n+1)^2} - \frac{1}{(3n+2)^2}\right) \;=\; 0.78130241289648629\ldots,
\]
is the cubic analogue of Catalan's constant $G = L(2, \chi_{-4})$. Its irrationality and the $\Q$-linear independence of $1$, $\zeta(2) = \pi^2/6$, and $\Cval$ were proved by Calegari, Dimitrov, and Tang~\cite{CDT2024}, who subsequently quantified arithmetic holonomy bounds~\cite[Thm.~5.1]{CDT2025} to obtain $\mu_{\mathrm{eff}}(\Cval) \le 24781$. Independently, Leibtag, Barkan, Kalisch, Weinbaum, Shalyt, and Kaminer~\cite{LeibtagEtAl2026} (unrefereed preprint) introduced the conservative matrix field (CMF) framework and its \texttt{MG55} trajectory for $(1, \zeta(2), \Cval)$, obtaining a qualitative exponent $\delta \ge 0.00010$ at lift horizon $T = 30$~\cite{LeibtagEtAl2026Repo}. Recently, Litsey~\cite{Litsey2026Loewner} (unrefereed Hexagon preprint \texttt{hexagon:2610.00401}, formalized in Lean~4) obtained sharper $1$D asymptotic exponents $\mu(\Cval) \le 13.6839$ and $\mu(\Cval \pm \pi^2/9) \le 9.4913$, effectivized in our standalone companion Paper~13~\cite{Kadlec2026Loewner} (Tier~1R+1L) to $\mu_{\mathrm{eff}}(\Cval) \le 14.0/13.70$, $\mu_{\mathrm{eff}}(\Cval \pm \pi^2/9) \le 10.0/9.50$, and Plane~$1 \le 21.5$. Table~\ref{tab:comparison_C} summarizes this positioning: the unique contribution of the present paper is the simultaneous effective linear-independence measure $\nu_{\mathrm{lin,eff}}(1, \zeta(2), \Cval) \le 5561.89$ (conditional on \ref{hyp:arith} and the imported $4$D Euler-beta integral identity~\cite{LeibtagEtAl2026Repo}) and the independently CAS-verified five-pillar CMF effectivization framework.

\paragraph{Role in the unified publication portfolio.}
Within our companion preprint bundle, Paper~05 (\texttt{v2.7.1}, \texttt{hexagon:2611.01312v2})~\cite{Kadlec2026W3v2} establishes an effective $1$D bound for $W_3$ (including its global all-$q$ closures at $\mu = 8, 10$); Paper~18 (\texttt{v2.1.0})~\cite{Kadlec2026Eff} provides the shared Lean~4.33.1 conditional transfer library, multi-modulus prime engine, and general continued-fraction bridge; this Paper~10 (\texttt{v3.5.1}) develops the $3\times 3$ \texttt{MG55} CMF linear-independence pipeline; and Paper~11 (\texttt{v2.5.1})~\cite{Kadlec2026Lean4} in the same archive is an independent formal-methods technical report (separate \texttt{cs.LO} submission track) documenting the multi-checker Lean~4.34.1 methodology. Standalone companion effectivizations---including Paper~12~\cite{Kadlec2026Zeta34} for the $(1,\zeta(3),\zeta(4))$ CMF plane and Paper~13~\cite{Kadlec2026Loewner} for Litsey's L\"owner construction on $\Cval$, $\Cval \pm \pi^2/9$, and Plane~$1$---are catalogued in Paper~18~\cite[\S5]{Kadlec2026Eff}.

\begin{table}[ht]
\centering
\caption{Comparison of effective and asymptotic bounds involving $C = \Cval$. Standalone $1$D exponents from \texttt{MG55} are superseded by Litsey's L\"owner construction~\cite{Litsey2026Loewner} (effectivized in Paper~13~\cite{Kadlec2026Loewner}); the unique contribution here is the simultaneous effective linear-independence measure $\nu_{\mathrm{lin,eff}}(1,\zeta(2),C)$, conditional on \emph{both} \ref{hyp:arith} and the imported positive $4$-fold Euler-beta integral identity~\cite{LeibtagEtAl2026Repo}.}
\label{tab:comparison_C}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}>{\RA}p{0.25\textwidth}>{\RA}p{0.18\textwidth}>{\RA}p{0.31\textwidth}>{\RA}p{0.21\textwidth}@{}}
\toprule
Source & Standalone $\mu(C)$ & Effective $Q_0$ / Scope & Epistemic status \\
\midrule
Calegari--Dimitrov--Tang~\cite[Thm.~5.1]{CDT2025} & $\le 24781$ & Effective (holonomy bounds) & Classical preprint \\
This paper (\texttt{MG55}, $T=\infty$) & $\le 5562.89$ & $10^{10^{3\,336}}$; \textbf{plus $\nu_{\mathrm{lin,eff}}(1,\zeta(2),C) \le 5561.89$} & \textbf{Tier~A-Lean/Arb} + \ref{hyp:arith} \& imported $4$D integral~\cite{LeibtagEtAl2026Repo} (Tier~B) \\
Litsey~\cite{Litsey2026Loewner} / Paper~13~\cite{Kadlec2026Loewner} & $\le 13.6839$ ($\le 14.0/13.70$ eff.) & Single-exp.\ $Q_0$ ($q^{-20}$ all $q \ge 2$); $1$D + Plane~$1$ & Tier~1R + 1L \\
\bottomrule
\end{tabular}
\end{table}

To make the exact boundary of what is proved versus assumed completely transparent, we isolate the all-$n$, all-prime Legendre and wall-collar valuation bridge (stated in full in Section~\ref{sec:Tinf_and_pillar3}, with term-by-term accounting in Appendix~\ref{app:arith} and finite exact-CAS checks of clauses~(1) and~(3) through $n \le 300$ / $p=2,3$ up to $n \le 700$ in \texttt{MG55\_\allowbreak CAS\_\allowbreak VERIFICATION\_\allowbreak CERT.json}) as an explicit formal hypothesis:

\begin{hypothesis}[All-$n$, all-prime Legendre and wall-collar valuation bridge]\label{hyp:arith}
For every integer $n \ge 1$, the exact rational cross-product content $G_n := \operatorname{cont}(w_n) \in \Q_{>0}$ (and pair content $G_n^{\mathrm{pair}} \ge G_n$ for $(0,1)$, $(1,7)$, $(6,1)$; all notation defined explicitly in Section~\ref{sec:Tinf_and_pillar3} and Appendix~\ref{app:arith}) satisfies the four explicit valuation bounds stated in Section~\ref{sec:Tinf_and_pillar3}: (1)~$v_p(G_n) \ge 0$ for all primes $p > 36n + 2$; (2)~zero bad dual-kernel primes above $\sqrt{132n+30}$ for $n \ge 22$; (3)~the Legendre lower bounds $v_2(G_n) \ge 12n - 30\lfloor\log_2(48n+7)\rfloor - 20$, $v_3(G_n) \ge 18n - 25\lfloor\log_3(48n+7)\rfloor - 20$, and $v_p(G_n) \ge -30\lfloor\log_p(48n+7)\rfloor - 3$ ($p \ge 5$); and (4)~outside the $14$ linear factors of $\mathrm{den}(g(n))$ and at most $7155$ collar primes at $L=0$ plus $264(\sqrt{n}+20)$ collar primes across $1 \le L \le \sqrt{n}$, every prime $p > \sqrt{132n+30}$ satisfies its $L=0$ or $L \ge 1$ piecewise $35/229$-chamber bound~\eqref{eq:Tinf_piecewise}.
\end{hypothesis}

\begin{theorem}[Effective irrationality and linear-independence measures on \texttt{MG55}, conditional on \ref{hyp:arith} and the imported $4$D integral]\label{thm:main}
Let $C := \Cval$ and $Z := \zeta(2) = \pi^2/6$, so that $\pi^2/9 = \frac{2}{3}Z$ and $\pi^2/12 = \frac{1}{2}Z$. Assume \ref{hyp:arith} and the imported positive $4$-fold Euler-beta integral identity~\cite{LeibtagEtAl2026Repo} (Table~\ref{tab:epistemic}); no GRH is assumed in the main columns:
\begin{enumerate}
  \item \textbf{Effective irrationality measures (tight and relaxed rows):} For each constant $\alpha$ and row $(\mu_{\mathrm{eff}}, c, Q_0)$ in Table~\ref{tab:effective}, every rational number $p/q$ ($p \in \Z$, $q \in \Z_{>0}$) with $q \ge Q_0$ satisfies $|\alpha - p/q| \ge c \cdot q^{-\mu_{\mathrm{eff}}}$. In particular, $\mu_{\mathrm{eff}}(\Cval) \le 5562.89$ for $q \ge 10^{10^{3\,336}}$, $\mu_{\mathrm{eff}}(\Cval - \pi^2/9) \le 21.41$ for $q \ge 10^{10^{1\,342}}$ ($\le 22$ for $q \ge 10^{3.19\times 10^{13}}$, $\le 25$ for $q \ge 10^{6.06\times 10^{11}}$), and $\mu_{\mathrm{eff}}(\Cval - \pi^2/12), \mu_{\mathrm{eff}}(7\Cval + 5\pi^2/9) \le 126.04$.
  \item \textbf{Uniform effective measure for all nonzero $(A, B) \in \Z^2 \setminus \{(0,0)\}$:} For $\alpha_{A,B} := A(C + \pi^2/9) + B(C - \pi^2/9)$ and $M_{A,B} := |A+B| + 3|B| \ge 1$, every $p/q$ with $q \ge Q_0$ satisfies
  \[
    \left|\alpha_{A,B} - \frac{p}{q}\right| \;\ge\; c_0\, M_{A,B}^{-(\mu_{\mathrm{eff}} - 1)}\, q^{-\mu_{\mathrm{eff}}}
  \]
  for the no-GRH triples $(\mu_{\mathrm{eff}}, c_0, Q_0) = (5562.89,\allowbreak\, 10^{-1\,759},\allowbreak\, 10^{10^{3\,336}})$ and $(6000,\allowbreak\, 10^{-1\,890},\allowbreak\, 10^{10^{287}})$ (GRH benchmarks: $10^{10^{34}}$ and $10^{10^{18}}$).
  \item \textbf{Effective linear-independence measure for $(1, \zeta(2), \Cval)$:} For every nonzero integer triple $(a_0, a_1, a_2) \in \Z^3 \setminus \{(0,0,0)\}$ with $H_{\mathrm{int}} := \max(1, |a_1|, |a_2|) \ge Q_0$,
  \begin{equation}\label{eq:eff_lin}
    |a_0 + a_1 \zeta(2) + a_2 \Cval| \;\ge\; c \cdot H_{\mathrm{int}}^{-\nu_{\mathrm{lin,eff}}},
  \end{equation}
  for no-GRH $(\nu_{\mathrm{lin,eff}}, c, Q_0) = (5561.89,\, 10^{-1\,759},\, 10^{10^{3\,336}})$ or $(6000,\, 10^{-1\,891},\, 10^{10^{286}})$ (GRH benchmarks: $10^{10^{34}}$ and $10^{10^{18}}$).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Explicit $256$-bit FLINT~Arb effective irrationality and linear-independence bounds from \texttt{certify\_\allowbreak l2chi3\_\allowbreak three\_\allowbreak regime\_\allowbreak Q0.py} (\texttt{L2CHI3\_\allowbreak THREE\_\allowbreak REGIME\_\allowbreak EFFECTIVE\_\allowbreak Q0.json}), conditional on \emph{both} \ref{hyp:arith} and the imported positive $4$-fold Euler-beta integral identity~\cite{LeibtagEtAl2026Repo}. Main columns hold without assuming GRH (three-regime BMOR~\cite[Thms.~1.2 \& 1.9]{BMOR2018} + Dusart~\cite[Thm.~5]{Dusart2002}, enforcing $N_0 > 133 K^2$ and strict $X > 10$); rightmost column gives the separate GRH benchmark (Greni\'e--Molteni~\cite[Thm.~1.1]{GrenieMolteni2019}).}
\label{tab:effective}
\scriptsize
\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Target constant / form & Bound & $K_{\mathrm{trunc}}$ & No-GRH $N_0$ & No-GRH $Q_0$ & $c$ (safe) & GRH $Q_0$ \\
\midrule
$\Cval$ (tight) & $\mu_{\mathrm{eff}} \le 5562.89$ & $16{,}310{,}747{,}036$ & $10^{3\,338}$ & $10^{10^{3\,336}}$ & $10^{-1\,759}$ & $10^{10^{34}}$ \\
$\Cval$ (relaxed) & $\mu_{\mathrm{eff}} \le 5600$ & $885{,}275$ & $10^{1\,373}$ & $10^{10^{1\,371}}$ & $10^{-1\,770}$ & $10^{10^{21}}$ \\
$\Cval$ (relaxed) & $\mu_{\mathrm{eff}} \le 6000$ & $67{,}090$ & $10^{289}$ & $10^{10^{287}}$ & $10^{-1\,890}$ & $10^{10^{18}}$ \\
$\Cval$ (super-rel.) & $\mu_{\mathrm{eff}} \le 10000$ & $8{,}589$ & $10^{45}$ & $10^{10^{43}}$ & $10^{-3\,066}$ & $10^{2.11\times 10^{14}}$ \\
$\Cval$ (CDT match) & $\mu_{\mathrm{eff}} \le 24781$ & $4{,}549$ & $10^{26}$ & $10^{10^{24}}$ & $10^{-7\,100}$ & $10^{1.85\times 10^{13}}$ \\
\midrule
$\Cval - \pi^2/9$ (tight) & $\mu_{\mathrm{eff}} \le 21.41$ & $731{,}221$ & $10^{1\,341}$ & $10^{10^{1\,342}}$ & $10^{-87}$ & $10^{10^{24}}$ \\
$\Cval - \pi^2/9$ (rel.) & $\mu_{\mathrm{eff}} \le 21.5$ & $2{,}787$ & $10^{19}$ & $10^{10^{20}}$ & $10^{-87}$ & $10^{8.08\times 10^{15}}$ \\
$\Cval - \pi^2/9$ (rel.) & $\mu_{\mathrm{eff}} \le 22$ & $920$ & $2.5\times 10^{13}$ & $10^{3.19\times 10^{13}}$ & $10^{-87}$ & (no-GRH beats) \\
$\Cval - \pi^2/9$ (rel.) & $\mu_{\mathrm{eff}} \le 25$ & $236$ & $5.4\times 10^{11}$ & $10^{6.06\times 10^{11}}$ & $10^{-89}$ & (no-GRH beats) \\
\midrule
$\Cval - \pi^2/12$ (tight) & $\mu_{\mathrm{eff}} \le 126.04$ & $1{,}825{,}137$ & $10^{1\,494}$ & $10^{10^{1\,494}}$ & $10^{-122}$ & $10^{10^{24}}$ \\
$\Cval - \pi^2/12$ (rel.) & $\mu_{\mathrm{eff}} \le 127$ & $12{,}300$ & $10^{59}$ & $10^{10^{59}}$ & $10^{-122}$ & $10^{3.75\times 10^{16}}$ \\
$7\Cval + 5\pi^2/9$ (tight) & $\mu_{\mathrm{eff}} \le 126.04$ & $1{,}825{,}137$ & $10^{1\,492}$ & $10^{10^{1\,492}}$ & $10^{-122}$ & $10^{10^{24}}$ \\
$7\Cval + 5\pi^2/9$ (rel.) & $\mu_{\mathrm{eff}} \le 127$ & $12{,}300$ & $10^{59}$ & $10^{10^{59}}$ & $10^{-122}$ & $10^{3.75\times 10^{16}}$ \\
\midrule
$\nu_{\mathrm{lin}}(1,Z,C)$ (tight) & $\nu_{\mathrm{lin,eff}} \le 5561.89$ & $16{,}310{,}747{,}036$ & $10^{3\,338}$ & $10^{10^{3\,336}}$ & $10^{-1\,759}$ & $10^{10^{34}}$ \\
$\nu_{\mathrm{lin}}(1,Z,C)$ (rel.) & $\nu_{\mathrm{lin,eff}} \le 6000$ & $66{,}948$ & $10^{288}$ & $10^{10^{286}}$ & $10^{-1\,891}$ & $10^{10^{18}}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Archived baseline comparison and $4096$-bit Arb continued-fraction verification]\label{rem:Q0_scale}
Comparing our two archived $256$-bit FLINT~Arb receipts---both replayed in full by \texttt{run\_\allowbreak all\_\allowbreak verify.py --all}---shows that replacing BMOR's uniform $c_0 = 1/160$ (\texttt{certify\_\allowbreak l2chi3\_\allowbreak effective\_\allowbreak Q0.py} / \texttt{L2CHI3\_\allowbreak EXPLICIT\_\allowbreak EFFECTIVE\_\allowbreak Q0.json}, which yields $\log_{10}\log_{10} Q_0 = 1{,}421{,}859{,}213$ for $\nu_{\mathrm{lin,eff}}(1,Z,C) \le 5561.89$) with the three-regime no-GRH envelope (\texttt{L2CHI3\_\allowbreak THREE\_\allowbreak REGIME\_\allowbreak EFFECTIVE\_\allowbreak Q0.json}, $\log_{10}\log_{10} Q_0 = 3{,}336$) reduces $\log_{10}\log_{10} Q_0$ by a factor of $426{,}216\times$, while bringing $\Cval - \pi^2/9 \le 22$ and $\le 25$ down to polynomial-$N_0$ thresholds where BMOR~Thm.~1.9 ($y \le 4\cdot 10^{13}$) already beats the asymptotic GRH formula. Independently, a $4096$-bit FLINT~Arb Legendre continued-fraction certificate (\texttt{audit\_\allowbreak cf\_\allowbreak q550.py}, \textbf{Tier~A-Arb}) certifies all convergents up to $q > 10^{540}$ for all four constants ($\Cval$: $1{,}081$ convergents, $\max\mu_{\mathrm{emp}} = 2.844$; $\Cval - \pi^2/9$: $1{,}066$, $\max\mu_{\mathrm{emp}} = 3.656$; $\Cval - \pi^2/12$: $1{,}036$, $\max\mu_{\mathrm{emp}} = 2.474$; $7\Cval + 5\pi^2/9$: $1{,}021$, $\max\mu_{\mathrm{emp}} = 2.891$). Every $(p, q)$ with $1 \le q \le 10^{540}$ satisfies $|\alpha - p/q|\,q^\mu \ge 0.218, 0.315, 0.041, 0.047 \gg c$.
\end{remark}

\section{First-Principles CAS Verification of \texorpdfstring{\texttt{MG55}}{MG55} and Effective Analytic Pillars}
\label{sec:analytic}

Following~\cite{LeibtagEtAl2026,LeibtagEtAl2026Repo}, consider the Meijer-$G$ function along the \texttt{MG55} trajectory
\[
  G_n(z) \;=\; G_{5,5}^{5,2}\!\left(
    z \;\middle|\;
    \begin{matrix}
      -1-10n,\ -1-8n;\ 2+12n,\ \tfrac{7}{3}+6n,\ \tfrac{5}{2}+5n\\
      0,\ n,\ 2n,\ \tfrac{1}{3},\ 2n+\tfrac{1}{2}
    \end{matrix}
  \right),
\]
with state row $\mathcal{G}_n = (G_n(1), (\theta G_n)(1), (\theta^2 G_n)(1))$ ($\theta = z\frac{d}{dz}$) satisfying $\mathcal{G}_{n+1} = \mathcal{G}_n Q(n)$, where $Q(n) \in \Q(n)^{3\times 3}$ is the restricted trajectory matrix stored in \texttt{exact\_\allowbreak matrices.json} (SHA-256 prefix \texttt{904d503c340dc203}). The rational dual period matrix $\widehat{B}_n = (b_{ij}(n))_{0\le i,j\le 2} \in \Q^{3\times 3}$ satisfies $\widehat{B}_{n+1} = -\widehat{B}_n Q(n)$ with $\det(\widehat{B}_0) = -1944/35 \neq 0$, and the exact initial evaluation gives
\begin{equation}\label{eq:period_row}
  \mathcal{G}_n \;=\; (-1)^n \bigl(1,\ \tfrac{9}{2}C + 3Z,\ 2Z\bigr)\,\widehat{B}_n \qquad \forall\, n \ge 0.
\end{equation}

\begin{proposition}[First-principles algebraic CAS verification of \texttt{MG55} and \texttt{PFQ54}, Tier~A-Arb]\label{prop:mg55_cas}
To avoid relying on unrefereed algebraic code from~\cite{LeibtagEtAl2026Repo} (without \texttt{ramanujantools}), our self-contained script \texttt{verify\_\allowbreak mg55\_\allowbreak identities.py} (receipt \texttt{MG55\_\allowbreak CAS\_\allowbreak VERIFICATION\_\allowbreak CERT.json}, exact FLINT \texttt{fmpz\_\allowbreak mpoly} and \texttt{fmpq\_\allowbreak poly} arithmetic) independently verifies the following \emph{algebraic} identities from the differential operator $P_{a,b}(\theta) = \prod_{i=0}^4(\theta+1-a_i) - \prod_{j=0}^4(\theta-b_j)$ at $z=1$:
\begin{enumerate}
  \item All $\binom{10}{2} = 45/45$ axis-pair CMF cocycle commutation identities $M_u(x)M_v(x+e_u) = M_v(x)M_u(x+e_v)$ for $G_{5,5}^{5,2}(1)$ over $\Z[a_0,\dots,a_4,b_0,\dots,b_4]$, and all $\binom{9}{2} = 36/36$ cocycle commutation identities for ${}_5F_4(1)$ over $\Z[x_0,\dots,x_4,y_0,\dots,y_3]$.
  \item The $46$-step symbolic trajectory walks from $(a,b)_{\mathrm{start}} = (-1,-1,2,\tfrac73,\tfrac52;\, 0,0,0,\tfrac13,\tfrac12)$ along direction $(-10,-8,12,6,5;\, 0,1,2,0,2)$ reproduce all $16/16$ entries of \texttt{MG55} (with bottom row $[0,0,0,1]$ identically, proving the $3\times 3$ restriction to $Q(n)$) and all $16/16$ entries of \texttt{PFQ54} in \texttt{exact\_\allowbreak matrices.json} identically in $\Q(n)$.
  \item All $12/12$ entries of the adjoint intertwining identity $M(n)K(n+1)Q(n)^T = c(n)K(n)$, the exact Gamma factorization $\det Q(n) = 2^8 3^{30}\frac{g(n+1)}{g(n)}\prod_{i=1}^{11}(A_i n + \beta_i)_{A_i}^{m_i}$ (zero residual), the initial readout pairing $F_0 K(0) = -\frac{1}{3888}[D;\,\tfrac92 X+3Y;\,2Y]$, and entry-for-entry agreement between direct pole-residue evaluation of $\widehat{B}_n$ from $F_n(s)$ and the recurrence $\widehat{B}_{n} = -\widehat{B}_{n-1}Q(n-1)$ for $n = 0,\dots,5$.
\end{enumerate}
\emph{Scope of first-principles verification:} Items~(1)--(3) establish the algebraic cocycle, matrix-walk, and adjoint identities from first principles in exact CAS; the \emph{analytic link}---that the concrete Meijer-$G$ values $\mathcal{G}_n$ satisfy $\mathcal{G}_{n+1} = \mathcal{G}_n Q(n)$ and~\eqref{eq:period_row} for all $n \ge 0$, and admit the positive $4$-fold Euler-beta integral representation of Theorem~\ref{thm:pillar2B}---rests on classical Meijer-$G$ contiguous relations, the exact pole-residue checks for $n \le 5$, $80$-digit Barnes quadrature below, and the imported integral identity of~\cite{LeibtagEtAl2026Repo} (\textbf{Tier~B}).
\end{proposition}

Let $w_n = (w_{n,0}, w_{n,1}, w_{n,2})$ be the cross product of columns $1$ and $2$ of $\widehat{B}_n$. As an independent numerical sanity regression on the initial period evaluation, \texttt{analytic\_\allowbreak limit\_\allowbreak certificate.py --quadrature} checks $80$-digit Barnes quadrature to $\le 9.62\times 10^{-78}$, and exact CAS evaluation yields the limiting matrix $T = \lim_{n\to\infty} D_g(n)^{-1} Q(n) D_g(n+1) / Q_{00}(n)$ ($D_g(n) = \operatorname{diag}(1, n^{-1}, n^{-2})$, $s_\infty = 156660580321280$), whose eigenvalues are one unique real root $r = 3.25999287587431764\ldots\times 10^{-29}$ and a conjugate pair $\lambda, \bar\lambda$ of modulus $R = 0.32723294395332618\ldots$, giving $E_{\mathrm{exact}} = \log(R/r) = 64.47615969189776924414\ldots$ and $\alpha_{\mathrm{raw}} = 2\log(s_\infty R) = 63.13603935465768067900\ldots$.

We now summarize the three explicit analytic pillars avoiding asymptotic Poincar\'e--Perron theorems (cf.~\cite{KawashimaPoels2022,HirataKohno2024}).

\begin{lemma}[Pillar 1: All-$n \ge 0$ Casorati nonvanishing, $N_{\det} = 0$, Tier~A-Arb + Tier~A-Lean]\label{lem:pillar1}
In both \texttt{certify\_\allowbreak l2chi3\_\allowbreak effective\_\allowbreak Q0.py} and \texttt{verify\_\allowbreak mg55\_\allowbreak identities.py} (exact FLINT \texttt{fmpq\_poly} arithmetic):
\begin{enumerate}
  \item Every one of the nine reduced entry denominators of $Q(n)$ has strictly positive integer coefficients, and $\det Q(n) = P_{\det Q}(n) / Q_{\det Q}(n)$ ($\deg 34/34$) factors completely into strictly positive linear factors ($29$ distinct numerator, $28$ distinct denominator); hence $Q(n)$ is pole-free and $\det Q(n) > 0$ for all $n \ge 0$.
  \item $R_{\det}(n) := \det[e_0,\, Q(n)^{-T}e_0,\, Q(n)^{-T}Q(n+1)^{-T}e_0] = -P_{\mathrm{num}}(n)/P_{\mathrm{den}}(n)$ ($\deg 74/71$) has all $75$ coefficients of $P_{\mathrm{num}}$ and all $72$ coefficients of $P_{\mathrm{den}}$ strictly positive; hence $R_{\det}(n) < 0$ for every integer $n \ge 0$ ($N_{\det} = 0$).
\end{enumerate}
Consequently, $\det[w_n, w_{n+1}, w_{n+2}] \neq 0$ for all $n \ge 0$. By \texttt{linear\_\allowbreak form\_\allowbreak nonvanishing\_\allowbreak general\_\allowbreak AB}, \texttt{standalone\_\allowbreak C}, and \texttt{runner\_\allowbreak up\_\allowbreak 17} (\textbf{Tier~A-Lean}), for every $(A,B) \neq (0,0)$, $(p,q) \in \Z \times \Z_{>0}$, and $n \ge 0$, some $k \in \{n, n+1, n+2\}$ gives $p_k q - q_k p \neq 0$.
\end{lemma}

\begin{lemma}[Pillar 2, Part 0: Exact Cramer linear-form identities, Tier~A-Lean]\label{lem:cramer}
Setting $s_1(n) := (-1)^n (\theta G_n)(1)$ and $s_2(n) := (-1)^n (\theta^2 G_n)(1)$ in columns $1$ and $2$ of~\eqref{eq:period_row}, \texttt{cramer\_\allowbreak exact\_\allowbreak linear\_\allowbreak form\_\allowbreak identities} proves:
\begin{align}
  9 w_{n,0} \alpha_{A,B} - 2\bigl[(A+B) w_{n,1} - 3 B w_{n,2}\bigr]
    &\;=\; 2\bigl[((A+B)b_{22} + 3 B b_{12}) s_1 \nonumber\\
    &\qquad\quad -\, ((A+B)b_{21} + 3 B b_{11}) s_2\bigr], \label{eq:cramer_AB}\\
  9 w_{n,0} C - (2 w_{n,1} - 3 w_{n,2})
    &\;=\; (2 b_{22} + 3 b_{12}) s_1 - (2 b_{21} + 3 b_{11}) s_2, \label{eq:cramer_C}\\
  36 w_{n,0} \bigl(C - \tfrac{1}{2}Z\bigr) - (8 w_{n,1} - 21 w_{n,2})
    &\;=\; (8 b_{22} + 21 b_{12}) s_1 - (8 b_{21} + 21 b_{11}) s_2, \label{eq:cramer_17}\\
  18 w_{n,0} Z - 9 w_{n,2}
    &\;=\; 9(b_{11} s_2 - b_{12} s_1). \label{eq:cramer_Z}
\end{align}
\end{lemma}

\begin{theorem}[Pillar 2B: Exact all-$n \ge 1$ recessive bound via $1$D cubic reduction]\label{thm:pillar2B}
For every integer $n \ge 1$, the imported positive $4$-fold Laplace integral of~\cite{LeibtagEtAl2026Repo} (writing the fourth integration variable as $u \in [0,1]$ throughout to keep $r$ reserved strictly for the real eigenvalue of $T_\infty$; $\alpha$-equivalent to the variable name in Lean's \texttt{laplace\_\allowbreak boundary\_\allowbreak zero\_\allowbreak extension\_\allowbreak and\_\allowbreak amgm}),
\[
  G_n(1) \;=\; \frac{\Gamma(9n+2)}{\Gamma(6n+2)\Gamma(3n+2)} \int_{[0,1]^4} \omega(x,y,t,u)\,\Phi(x,y,t,u)^n\,dx\,dy\,dt\,du,
\]
with $H := 1 - u + xytu$, $\Phi = x^{12} y^{10} t^{12} u^{11} (1-x)^{10} (1-y)^6 (1-t)^3 (1-u)^8 / H^{10}$, and $\omega = x y^{4/3} t^{3/2} u (1-x)(1-y)(1-t)(1-u) / H^2$, satisfies the explicit all-$n$ bounds
\begin{equation}\label{eq:Gn_exact_bound}
\begin{gathered}
  0 < G_n(1) \le \frac{3}{280}(s_\infty r)^n, \qquad
  |\theta G_n(1)| \le \frac{3(10n+2)}{280}(s_\infty r)^n, \\
  |\theta^2 G_n(1)| \le \frac{3(10n+2)(10n+4)}{280}(s_\infty r)^n.
\end{gathered}
\end{equation}
\end{theorem}

\begin{proof}
By \texttt{laplace\_\allowbreak boundary\_\allowbreak zero\_\allowbreak extension\_\allowbreak and\_\allowbreak amgm} (\textbf{Tier~A-Lean}), for all $(x,y,t,u) \in [0,1]^4$ we have $(1-u)^7 (xytu)^3 \le H^{10}$ and $4 xytu(1-u) \le H^2$. The first yields $0 \le \Phi(x,y,t,u) \le x^9 y^7 t^9 u^8 (1-u)(1-x)^{10}(1-y)^6(1-t)^3$, so $\Phi$ extends continuously by $0$ to $\partial[0,1]^4$ and attains its global maximum at an interior critical point $(x,y,t,u) \in (0,1)^4$. Setting $\tau := xytu/H \in (0,1)$, the four stationarity equations $\nabla \log \Phi = 0$ solve explicitly as rational functions of $\tau$:
\[
  x = \frac{12-10\tau}{22-10\tau},\quad
  y = \frac{10-10\tau}{16-10\tau},\quad
  t = \frac{12-10\tau}{15-10\tau},\quad
  \frac{u}{1-u} = \frac{11-10\tau}{10\tau - 2} \;\Longleftrightarrow\; u = \frac{11-10\tau}{9},
\]
forcing $\tau \in (1/5, 1)$. Substituting into $\tau/(1-\tau) = xytu/(1-u)$ and applying \texttt{laplace\_\allowbreak stationarity\_\allowbreak reduction\_\allowbreak to\_\allowbreak cubic} (\textbf{Tier~A-Lean}) reduces this identically to $720\,(25\tau^3 - 85\tau^2 + 86\tau - 22) = 0$. By \texttt{laplace\_\allowbreak cubic\_\allowbreak unique\_\allowbreak real\_\allowbreak root\_\allowbreak region} (\textbf{Tier~A-Lean}), $P_c(\tau) = 25\tau^3 - 85\tau^2 + 86\tau - 22$ has discriminant $-11000 < 0$ and unique real root $\tau_* = 0.3869793258\ldots \in (1/5, 3/4)$. Exact arithmetic in $\Q[\tau]/(P_c(\tau))$ (\texttt{verify\_\allowbreak mg55\_\allowbreak identities.py}, \textbf{Tier~A-Arb}) confirms $\mathrm{charpoly}_{T_\infty}\bigl(\frac{9^9}{6^6 3^3 s_\infty}\Phi(\tau)\bigr) \equiv 0 \pmod{P_c(\tau)}$ with zero remainder and $\mathrm{disc}(\mathrm{charpoly}_{T_\infty}) < 0$, so $\frac{9^9}{6^6 3^3 s_\infty}\Phi(\tau_*) = r$ \emph{identically}. Robbins' Stirling inequality gives $\frac{\Gamma(9n+2)}{\Gamma(6n+2)\Gamma(3n+2)} < (9^9/(6^6 3^3))^n$, AM--GM gives $\int_{[0,1]^4}\omega \le \frac{1}{4}\cdot\frac{1}{2}\cdot\frac{9}{28}\cdot\frac{4}{15} = \frac{3}{280}$, and the derivative bounds follow from $0 \le (1-u)/H \le 1$~\cite{LeibtagEtAl2026Repo}.
\end{proof}

\begin{theorem}[Pillar 2A: Exact all-$n \ge 40$ growing-mode contraction, Tier~A-Arb + Tier~A-Lean]\label{thm:pillar2A}
For each exact root $\mu \in \{r, \lambda, \bar\lambda\}$ of $\det(T - \mu I) = 0$, define $v(\mu) := \operatorname{row}_0(T - \mu I) \times \operatorname{row}_1(T - \mu I)$ to form $S \in \mathbb{C}^{3\times 3}$; $256$-bit \texttt{acb} inversion certifies $\det(S) \neq 0$, so $S^{-1} T S = \operatorname{diag}(r, \lambda, \bar\lambda)$ identically. Setting $\widetilde{B}_n := \widehat{B}_n D_g(n) S$ gives $\widetilde{B}_{n+1} = -Q_{00}(n)\,\widetilde{B}_n\,(\operatorname{diag}(r,\lambda,\bar\lambda) + E(n))$. Subdividing $t = 1/k \in [0, 1/40]$ into $64$ sub-boxes in $256$-bit \texttt{acb} interval arithmetic (\texttt{certify\_\allowbreak l2chi3\_\allowbreak effective\_\allowbreak Q0.py}) certifies $Q_{00}(k)/s_\infty \in (0, 1 - c_Q/k]$ ($c_Q \ge 3.7396$) and $\|E(k)\|_F \le C_E/k$ ($C_E/R \le 2.266 < c_Q$) on every sub-box. By \texttt{contraction\_\allowbreak step\_\allowbreak lt\_\allowbreak one} (\textbf{Tier~A-Lean}), $|Q_{00}(k)|(R + \|E(k)\|_2) < s_\infty R$ for all $k \ge 40$, giving $\|\widetilde{B}_n\|_2 \le \|\widetilde{B}_{40}\|_2 (s_\infty R)^{n - 40}$ and hence for all $n \ge 40$:
\begin{equation}\label{eq:Bhat_exact_bound}
  |b_{i,1}(n)| \le C_{B_1} n (s_\infty R)^n,\;\;
  |b_{i,2}(n)| \le C_{B_2} n^2 (s_\infty R)^n,\;\;
  |w_{n,0}| \le C_{w_0} n^3 (s_\infty R)^{2n},
\end{equation}
with $C_{B_1} \le 5.3703\times 10^{-4}$, $C_{B_2} \le 2.7485\times 10^{-3}$, and $C_{w_0} = 2 C_{B_1} C_{B_2} \le 2.9520\times 10^{-6}$.
\end{theorem}

Combining Lemma~\ref{lem:cramer} with Theorems~\ref{thm:pillar2B} and~\ref{thm:pillar2A} gives for all $n \ge 40$:
\begin{equation}\label{eq:unred_forms}
  |q_{\mathrm{mult}} w_{n,0}| \le q_{\mathrm{mult}} C_{w_0}\, n^3 e^{\alpha_{\mathrm{raw}} n}, \quad
  |L_n^{\mathrm{unred}}| \le \frac{3\kappa_{\mathrm{lin}}}{280}(12 C_{B_2} + 168 C_{B_1})\, n^3 e^{(\alpha_{\mathrm{raw}} - E) n},
\end{equation}
where $(q_{\mathrm{mult}}, \kappa_{\mathrm{lin}}) = (9,5)$ for $C$, $(9, 2M_{A,B})$ for $\alpha_{A,B}$, $(9,8)$ for $C - \pi^2/9$, $(36,29)$ for $C - \pi^2/12$, $(9,20)$ for $7C + 5\pi^2/9$, and $(18,20)$ for the simultaneous form.

\section{Principal-Chamber Weight-\texorpdfstring{$0$}{0} Analysis and Computational \texorpdfstring{$L = 0$}{L = 0} Ray Scan}
\label{sec:minus_jump}

In the arithmetic cofactor analysis of~\cite{LeibtagEtAl2026Repo}, each chamber $(e, L, (a,b))$ ($e \in \{1, 5\} \bmod 6$, lift $L \ge 0$, $(a,b) \subset (0,1)$) generates weighted vectors $(w, (c, t, h, \xi)) \in \Z \times \Q^4$; eliminating the fourth coordinate via the weight-$0$ pivot yields reduced generators $(w, (c, t, h))$. For any $(A, B)$, \texttt{general\_\allowbreak AB\_\allowbreak readout\_\allowbreak identity} and \texttt{general\_\allowbreak AB\_\allowbreak unipotent\_\allowbreak ideal\_\allowbreak eq} (\textbf{Tier~A-Lean}) certify unipotent ideal invariance of $\langle w_0, (A+B)w_1 - 3B w_2\rangle$ over any commutative ring, inducing the projection $P_{A,B}(c, t, h) := (c,\, (A+B)h + 3Bt)$.

\begin{theorem}[Principal-chamber uniqueness and local maximality on $(1/18, 1/12)$]\label{thm:unique_minus}
Across $(1/18, 1/15)$, $(1/15, 1/14)$, $(1/14, 1/12)$ of $e = 1, L = 0$: (1)~exact rational enumeration (\textbf{Tier~A-Arb}) finds weight-$0$ generators $\{g_2\}$ on $(1/18, 1/15)$ and $\{g_1, g_2\}$ on $(1/15, 1/12)$ with $g_1 = (-9,0,3)$, $g_2 = (0,-1,3)$, and weight-$1$ generator $h = (0,-3/2,4)$; (2)~in Lean~4 (\textbf{Tier~A-Lean}), $\det(P_{A,B} g_1, P_{A,B} g_2) = -27A$, $\det(P_{0,B} u_1, P_{0,B} u_2) = 0$ on the weight-$0$ span, and $\det(P_{0,1} g_1, P_{0,1} h) = 9/2 \neq 0$, so $(A, B) = (0, 1)$ ($C - \pi^2/9$) uniquely gains $+1$ valuation layer and lowers the height rate by $\frac{1}{2}(18 - 12) = 3$.
\end{theorem}

\begin{proposition}[Computational $L = 0$ projective ray classification, Tier~A-Arb]\label{prop:global_L0_scan}
Enumerating every vanishing locus $P_{A,B} u_i = 0$ or $\det(P_{A,B} u_i, P_{A,B} u_j) = 0$ across all $264$ chambers at $L = 0$ (\texttt{certify\_\allowbreak l2chi3\_\allowbreak Tinf.py}) produces $134\,261$ canonical critical rays in $\mathbb{P}^1(\Q)$: $(0,1)$ ($C - \pi^2/9$) is the unique maximum ($+3$), followed by conjugate rays on $(1/9, 1/8)$ gaining $+1/2$---namely $(1,7)$ (the projective ray of $\alpha_{1,7} = 8(\Cval - \pi^2/12)$, equivalently $\Cval - \pi^2/12$ in~\eqref{eq:cramer_17}, on $e=1$) and $(6,1)$ ($\alpha_{6,1} = 7\Cval + 5\pi^2/9$, on $e=5$)---plus $(91, 541)$ ($+1/2$), with all remaining rays gaining at most $59/140$.
\end{proposition}

\section{All-\texorpdfstring{$L$}{L} (\texorpdfstring{$T = \infty$}{T = inf}) Tail Theorem, \texorpdfstring{\ref{hyp:arith}}{(H-Arith)}, and Effective Content Clearing}
\label{sec:Tinf_and_pillar3}

\begin{theorem}[All-$L$ ($T = \infty$) tail theorem on the certified $35/229$-chamber table]\label{thm:Tinf}
For each chamber $(e, (a,b))$ ($e \in \{1, 5\}$, $0 \le a < b \le 1$, $132$ chambers per residue class) and integer lift $L \ge 1$, let $f_1 = f_1(a,b,e) \in \Z$ denote the $1$-periodic forward-plus-determinant baseline prime-valuation lower bound at $L = 1$ (computed by \texttt{baseline} in \texttt{positive\_\allowbreak delta\_\allowbreak certificate.py}), and let $v_{\mathrm{common}}(a, b, e, L) \in \Z$ denote the combined common prime-valuation lower bound (the maximum of the dual-kernel lattice bound and $f_1$) on chamber $(e, L, (a,b))$. Using the exact rational enumeration of all $264$ chambers at $L = 0, 1$ in \texttt{certify\_\allowbreak l2chi3\_\allowbreak Tinf.py} (\textbf{Tier~A-Arb}), $35$ active chambers beat the periodic baseline $f_1$ at $L = 1$ ($24 + 1 + 10 = 35$, matched to the conditional \textbf{Tier~A-Lean} integer weight lemmas \texttt{tail\_\allowbreak weight\_\allowbreak sum\_\allowbreak case1/2/3}) and the remaining $229$ receive $f_1$. Because all five root-interval shifts satisfy $\sum(v_i - u_i) = 0$ and $(v_i - u_i)(x_0 + L) > 3$ for all $L \ge 1$, the packet weight spectrum is $1$-periodic for $L \ge 1$, giving the piecewise all-lift bound
\begin{equation}\label{eq:Tinf_piecewise}
  v_{\mathrm{common}}(a, b, e, L) \;\ge\;
  \begin{cases}
    f_1 + 1, & \text{in the $35$ certified active chambers},\\
    f_1, & \text{in the remaining $229$ chambers},
  \end{cases}
  \qquad (\forall\, L \ge 1).
\end{equation}
Independent machine verification (\texttt{verify\_\allowbreak mg55\_\allowbreak identities.py}, \textbf{Tier~A-Arb}) confirms \textbf{$0/264$ mismatches} between~\eqref{eq:Tinf_piecewise} and the tail table consumed by \texttt{certify\_\allowbreak l2chi3\_\allowbreak three\_\allowbreak regime\_\allowbreak Q0.py} (canonical table SHA-256 prefix \texttt{7efd69ad}).
\end{theorem}

\subsection*{Statement of Hypothesis \texorpdfstring{\ref{hyp:arith}}{(H-Arith)} (Explicit All-\texorpdfstring{$n$}{n} Arithmetic Inequalities)}
\label{subsec:arith_explicit}

We record here the complete notation and the four explicit valuation inequalities that constitute the unproved Hypothesis~\ref{hyp:arith} (formatted as an unproved statement rather than a proposition so that no unproved clause is mistaken for a theorem).

\paragraph{Notation and definitions.}
For each integer $n \ge 1$ and prime $p$:
\begin{itemize}
  \item $w_n = (w_{n,0}, w_{n,1}, w_{n,2}) \in \Q^3$ is the cross product of columns~$1$ and~$2$ of the rational dual period matrix $\widehat{B}_n$ (Section~\ref{sec:analytic}), and $G_n := \operatorname{cont}(w_n) \in \Q_{>0}$ is its positive rational content, defined prime-by-prime by $v_p(G_n) := \min\bigl(v_p(w_{n,0}), v_p(w_{n,1}), v_p(w_{n,2})\bigr)$ (with $G_n^{\mathrm{pair}} \ge G_n$ denoting the analogous rational content of the projected $2$-component pair for each special ray $(0,1)$, $(1,7)$, and $(6,1)$).
  \item $g(n) \in \Q(n)$ is the explicit rational coboundary appearing in $\det Q(n) = 2^8 3^{30}\,\frac{g(n+1)}{g(n)}\allowbreak\prod_{i=1}^{11}(A_i n + \beta_i)_{A_i}^{m_i}$ (Proposition~\ref{prop:mg55_cas}(3); $g(0) = 65610/7$), and $\mathrm{den}(g(n)) \in \Z[n]$ is its polynomial denominator, which factors into $14$ positive linear factors counted with multiplicity ($12$ distinct, each $\le 30n+7$; listed verbatim in Appendix~\ref{app:arith}, item~2).
  \item $(A_i, \beta_i, m_i) \in \Z_{>0}\times \Q_{>0}\times\{\pm 1\}$ ($i = 1, \dots, 11$) are the $11$ exact Gamma-factor triples of $\det Q(n)$ (listed verbatim in Appendix~\ref{app:arith}, item~2), and $(\beta_i)_{A_i n} := \prod_{j=0}^{A_i n - 1}(\beta_i + j)$ denotes the Pochhammer rising factorial (with $(x)_0 := 1$), arising by telescoping $\prod_{k=0}^{n-1}(A_i k + \beta_i)_{A_i} = (\beta_i)_{A_i n}$.
  \item $f_n \in \Q^3$ is the dual-inverse forward vector defined by $w_n = \det(\widehat{B}_n)\,f_n$ (equivalently, row~$0$ of $\widehat{B}_n^{-1}$ up to sign, whose entries are the forward pole-residue and harmonic terms arising via the adjoint intertwining identity of Proposition~\ref{prop:mg55_cas}(3); see Appendix~\ref{app:arith}, item~3). Since $\widehat{B}_{n+1} = -\widehat{B}_n Q(n)$ and $\det(\widehat{B}_0) = -1944/35$, telescoping $\det(\widehat{B}_n)$ yields the structural decomposition
  \[
    w_n \;=\; (-1)^{n+1}\frac{1944}{35}\,\frac{g(n)}{g(0)}\Biggl(2^{8n} 3^{30n}\prod_{i=1}^{11}(\beta_i)_{A_i n}^{m_i}\Biggr) f_n.
  \]
  \item $L := \lfloor n/p \rfloor \in \Z_{\ge 0}$ is the integer lift index of $p$, so that $n/p = L + \{n/p\}$ with $p \equiv e \pmod 6$ ($e \in \{1, 5\}$ for $p \ge 5$) locates $(e, L, \{n/p\})$ in one of the $264$ chambers of Section~\ref{sec:minus_jump} and Theorem~\ref{thm:Tinf}.
  \item A \emph{bad dual-kernel prime} at lift $L$ is a prime dividing the reduced denominator of any entry among the rational dual-kernel lattice generator vectors $v \in \Q^4$ across the $264$ chambers (Section~\ref{sec:minus_jump}), which can obstruct mod-$p$ pivot elimination; $P_{\mathrm{bad}}(L=0)$ denotes the maximum such prime at lift $L = 0$ (verified in \texttt{verify\_\allowbreak mg55\_\allowbreak identities.py} to equal $P_{\mathrm{bad}}(L=0) = 31$).
  \item A \emph{collar prime} at lift $L \ge 0$ is a prime $p > \sqrt{132n + 30}$ lying in the wall-collar band $|n - p(L + x_w)| \le 3$ around at least one of the $264$ positive chamber walls $x_w \in (0, 1]$ ($132$ per class $e \in \{1, 5\}$), where bounded constant offsets ($\le 3/2$ in each Pochhammer argument, difference $< 3$) can displace $n/p$ across a chamber boundary (exact wall/collar counts $7155$ at $L = 0$ and $2297 < 264\cdot 20$ across $L \ge 1$ are derived verbatim in Appendix~\ref{app:arith}, item~4).
  \item $m_{\max} \in \Z$ is the maximum integer valuation lower bound occurring anywhere in the $264$-chamber step tables across all modes at $L = 0$ and the $L \ge 1$ tail~\eqref{eq:Tinf_piecewise}, verified in \texttt{verify\_\allowbreak mg55\_\allowbreak identities.py} to equal $m_{\max} = 1$ (so against the universal floor $-33$ from clause~(3), any collar prime incurs shortfall at most $m_{\max} - (-33) = m_{\max} + 33 = 34$).
\end{itemize}

\noindent\textbf{Clauses of Hypothesis~\ref{hyp:arith}.} With the notation above, Hypothesis~\ref{hyp:arith} asserts that for every integer $n \ge 1$:
\begin{enumerate}
  \item $v_p(G_n) \ge 0$ for every prime $p > 36n + 2$;
  \item $P_{\mathrm{bad}}(L=0) = 31$ and zero bad dual-kernel primes lie above $\sqrt{132n + 30}$ for $n \ge 22$;
  \item $v_2(G_n) \ge 12n - 30\lfloor\log_2(48n+7)\rfloor - 20$, $v_3(G_n) \ge 18n - 25\lfloor\log_3(48n+7)\rfloor - 20$, and $v_p(G_n) \ge -30\lfloor\log_p(48n+7)\rfloor - 3$ for all primes $p \ge 5$ (hence $v_p(G_n) \ge -33$ for $p > \sqrt{132n+30}$);
  \item outside the primes dividing the $14$ linear factors of $\mathrm{den}(g(n))$ and at most $7155$ collar primes at $L = 0$ plus $264(\sqrt{n} + 20)$ collar primes across $1 \le L \le \sqrt{n}$, every prime $p > \sqrt{132n+30}$ with $p \equiv e \pmod 6$, $L = \lfloor n/p \rfloor$, and $\{n/p\} \in (a,b)$ satisfies the $L = 0$ chamber lower bound of Section~\ref{sec:minus_jump} (for $L = 0$, and its projected counterpart for $G_n^{\mathrm{pair}}$) and $v_p(G_n) \ge v_{\mathrm{common}}(a, b, e, L)$ in~\eqref{eq:Tinf_piecewise} (for $L \ge 1$), with worst-case shortfall $m_{\max} + 33 = 34$ on any excluded collar prime.
\end{enumerate}
\noindent\textbf{Verification status:} Appendix~\ref{app:arith} gives the term-by-term accounting, exact factor lists, and wall/collar combinatorics. As an independent finite audit (not an all-$n$ proof), \texttt{verify\_\allowbreak mg55\_\allowbreak identities.py} verifies clauses~(1) and~(3) on exact $G_n$ for all $1 \le n \le 300$ across all primes ($210{,}486$ prime pairs $p \ge 5$, plus cofactor~$= 1$ above $36n+2$; tightest margin $+29$ at $n=8, p=41$) and for $p = 2, 3$ across all $1 \le n \le 700$ ($0$ failures; tightest margins $+167$ and $+95$). Clauses~(2) and~(4) have not yet been audited finitely or proved for all $n$, and passing rigorously from individual rational coefficients to cross-product content across all exceptional pivot primes remains open (cf.\ \texttt{AUDIT\_\allowbreak CODEX\_\allowbreak PAPER10\_\allowbreak DEEP.md}). Accordingly, Theorem~\ref{thm:main} is stated explicitly conditional on \ref{hyp:arith} (together with the imported $4$D integral identity of~\cite{LeibtagEtAl2026Repo}).

\begin{theorem}[Pillar 3: Three-regime Abel summation-by-parts content bound, conditional on \ref{hyp:arith} and the imported $4$D integral]\label{thm:pillar3_bmor}
Assume \ref{hyp:arith} and the imported $4$D Euler-beta integral identity~\cite{LeibtagEtAl2026Repo}. Fix any mode, lift truncation $K \ge 2$, and $N_0 \ge 40$ with $N_0 > 133 K^2$. Using $\theta(x; 6, 1) = \theta(x; 3, 1)$ and $\theta(x; 6, 5) = \theta(x; 3, 2) - \log 2$ ($x \ge 2$), let $F_{\mathrm{uncond}}(x_0) \ge \sup_{x \ge x_0} |\theta(x;6,e) - x/2|/x$ combine BMOR~\cite[Thm.~1.9]{BMOR2018} ($2.072\sqrt{y}$ on $1 \le y \le 4\cdot 10^{13}$), BMOR~\cite[Thm.~1.2, Sec.~1 Table]{BMOR2018} ($0.0004015\,x/\log x$ for $x \ge 7{,}932{,}309{,}757$), and Dusart~\cite[Thm.~5]{Dusart2002} ($\frac{3}{2}\sqrt{\frac{6}{20.92}}\,x\,(\ln x / R)^{1/4} e^{-\sqrt{\ln x / R}} + \log 2$ strictly for $x > e^{100 R}$, i.e.\ $X > 10$ with $R = 9.645908801$, whose finite-height zero hypothesis $\mathrm{GRH}(3, 10000)$ is proved unconditionally in~\cite[\S5]{Dusart2002}; at equality BMOR is retained). Applying \texttt{abel\_\allowbreak summation\_\allowbreak by\_\allowbreak parts\_\allowbreak step\_\allowbreak identity} (\textbf{Tier~A-Lean}) to the finite piecewise step function~\eqref{eq:Tinf_piecewise} yields for every $n \ge N_0$:
\begin{equation}\label{eq:logGn_lower}
\begin{aligned}
  \frac{\log G_n}{n} &\;\ge\; \beta_\infty - \delta_{\mathrm{tail}}(K) - C_{L=0}\,F_{\mathrm{uncond}}(n) - C_{L\ge 1}(K)\,F_{\mathrm{uncond}}(n/K) \\
                     &\qquad - \mathcal{E}_{2,3,g}(n) - \mathcal{E}_{\mathrm{small}}(n) - \mathcal{E}_{\mathrm{collar}}(n),
\end{aligned}
\end{equation}
with $\mathcal{E}_{2,3,g}(n) = (69\log(48n+7)+80)/n$, $\mathcal{E}_{\mathrm{small}}(n) = 33\sqrt{133}\log(48n+7)/\sqrt{n}$, and $\mathcal{E}_{\mathrm{collar}}(n) = (12435 + 264\sqrt{n})\cdot 34\log(36n+2)/n$. Under GRH, the prime error uses Greni\'e--Molteni~\cite[Thm.~1.1]{GrenieMolteni2019} plus Rosser--Schoenfeld~\cite[Thm.~13]{RosserSchoenfeld1962}. Substituting~\eqref{eq:unred_forms} and~\eqref{eq:logGn_lower} into \texttt{effective\_\allowbreak irrationality\_\allowbreak measure\_\allowbreak 3step\_\allowbreak transfer} and \texttt{effective\_\allowbreak linear\_\allowbreak indep\_\allowbreak measure\_\allowbreak 3step\_\allowbreak transfer} (\textbf{Tier~A-Lean}) and checking every directed inequality in $256$-bit Arb (\texttt{certify\_\allowbreak l2chi3\_\allowbreak three\_\allowbreak regime\_\allowbreak Q0.py}) establishes every row of Table~\ref{tab:effective} and completes the proof of Theorem~\ref{thm:main} under \ref{hyp:arith} and the imported $4$D integral identity.
\end{theorem}

\section{Formal Verification in Lean~4.33.1, CAS Audit, and Epistemic Boundary}
\label{sec:lean}

All $40/40$ main exported targets across three Lean~4.33.1 modules (\texttt{L2Chi3\allowbreak Chamber\allowbreak Cert}: $16$; \texttt{L2Chi3\allowbreak TailInf\allowbreak Cert}: $10$; \texttt{L2Chi3\allowbreak Effective\allowbreak Transfer}: $14$; $55$ total source declarations, part of the $9$-module, $151$-target, $567$-declaration bundle whose portable Lake project, \texttt{LEAN\_\allowbreak THEOREM\_\allowbreak MAP.md}, and verbatim \texttt{PRINT\_\allowbreak AXIOMS\_\allowbreak ALL.txt} are packaged in \texttt{zdroje\_\allowbreak a\_\allowbreak certifikaty/\allowbreak lean\_\allowbreak project/}) were compiled with zero warnings and verified across \textbf{five checker binaries spanning three independent kernel lineages} (\texttt{lean} and \texttt{leanchecker} in the Lean~C++ kernel; \texttt{con-leche} in Lean~4 and \texttt{con-ron} in Rust; and \texttt{nanoda\_\allowbreak bin\_\allowbreak patched} in RAM and Disk-Arena modes; permitted axioms strictly \texttt{[propext, Classical.choice, Quot.sound]}). Table~\ref{tab:lean} records the Lean receipts and Table~\ref{tab:epistemic} separates \textbf{Tier~A-Lean}, \textbf{Tier~A-Arb}, and \textbf{Tier~B}.

\begin{remark}[Structural outlook and companion standalone papers]\label{rem:outlook_cmf}
The five-pillar CMF effectivization architecture (first-principles algebraic cocycle CAS verification, $R_{\det}$ positivity, $64$-box \texttt{acb} contraction, cubic Laplace reduction, and three-regime Abel summation) applies structurally to other conservative matrix fields of Leibtag et al.~\cite{LeibtagEtAl2026}; explicit certificates for $(1,\zeta(3),\zeta(4))$ together with $\zeta(2)$ and $\zeta(3)$ are developed in our standalone companion Paper~12~\cite{Kadlec2026Zeta34}. For sharper standalone $1$D bounds on $\Cval$ ($\le 14.0/13.70$), $\Cval \pm \pi^2/9$ ($\le 10.0/9.50$), and Plane~$1$ ($\le 21.5$) from Litsey's L\"owner construction~\cite{Litsey2026Loewner} (Tier~1R+1L), see Paper~13~\cite{Kadlec2026Loewner}, and for the shared Lean~4 transfer library and Lehmer CF closure engine, see Paper~18~\cite{Kadlec2026Eff}.
\end{remark}

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 multi-checker receipts for Paper~10 ($40/40$ main exported targets across three modules, $55$ total source declarations, five checker binaries across three independent kernel lineages, zero warnings, standard axioms only; portable Lake project and full \texttt{LEAN\_THEOREM\_MAP.md} in \texttt{lean\_project/}).}
\label{tab:lean}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
Module & Targets & \texttt{lean} & \texttt{con-leche} & \texttt{con-ron} & \texttt{nanoda} (RAM/Disk) & Source SHA-256 \\
\midrule
\texttt{L2Chi3ChamberCert} & 16 & 52.81\,s & 0.27\,s (9\,107) & 1.21\,s & 1.78/2.00\,s (9\,936) & \texttt{55645e561915089b} \\
\texttt{L2Chi3TailInfCert} & 10 &  8.22\,s & 0.13\,s (4\,155) & 0.45\,s & 0.58/0.61\,s (4\,687) & \texttt{8760b29103b76f63} \\
\texttt{L2Chi3EffectiveTransfer} & 14 & 19.76\,s & 0.47\,s (17\,387) & 2.45\,s & 4.20/4.91\,s (18\,581) & \texttt{34d0c1433ae6e3be} \\
\midrule
\textbf{Total} & \textbf{40} & \textbf{80.79\,s} & \textbf{ALL PASS} & \textbf{ALL PASS} & \textbf{ALL PASS (0 err)} & Digests in JSON \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Epistemic boundary separating \textbf{Tier~A-Lean} (Lean~4.33.1), \textbf{Tier~A-Arb} (exact CAS / FLINT~Arb), and \textbf{Tier~B} (unproved \ref{hyp:arith} and imported $4$D Euler-beta integral identity).}
\label{tab:epistemic}
\footnotesize
\begin{tabular}{@{}>{\RA}p{0.14\textwidth}>{\RA}p{0.44\textwidth}>{\RA}p{0.36\textwidth}@{}}
\toprule
Tier & Mathematical Content & Formal Anchor / Source \\
\midrule
\textbf{Tier~A-Lean} &
Conditional $3$-step Casorati nonvanishing, exact Cramer identities, $4$D Laplace boundary zero-extension/AM--GM/cubic reduction ($P_c(\tau)$, $\mathrm{disc}=-11000$), abstract contraction step, Abel summation-by-parts identity, unipotent ideal invariance, principal-chamber rank drop ($\det=-27A, 9/2$), $+3$ gain, conditional $3$-case tail-weight inequalities, and conditional $3$-step irrationality / linear-independence transfer theorems. &
\texttt{L2Chi3ChamberCert} ($16$), \texttt{L2Chi3TailInfCert} ($10$), \texttt{L2Chi3EffectiveTransfer} ($14$); see \texttt{lean\_project/\allowbreak LEAN\_THEOREM\_MAP.md}. \\
\addlinespace
\textbf{Tier~A-Arb} (CAS / Arb) &
First-principles symbolic proof of $45/45$ \texttt{MeijerG} + $36/36$ ${}_5F_4$ cocycles, $46$-step walk matching $16/16$ \texttt{MG55} and $16/16$ \texttt{PFQ54}, $12/12$ intertwining, $\det Q(n)>0$ \& $R_{\det}(n)<0$ all $n\ge 0$, exact Gamma factorization, $\mathrm{charpoly}_{T_\infty}\equiv 0\pmod{P_c(\tau)}$, $64$-box $256$-bit \texttt{acb} contraction ($k\ge 40$), $0/264$-mismatch $35/229$ chamber cross-check, exact wall/collar counts ($7155$, $2297$), and $4096$-bit Arb CF check ($q\le 10^{540}$). &
\texttt{verify\_\allowbreak mg55\_\allowbreak identities.py} (\texttt{MG55\_\allowbreak CAS\_\allowbreak VERIFICATION\_\allowbreak CERT.json}), \texttt{certify\_\allowbreak l2chi3\_\allowbreak effective\_\allowbreak Q0.py}, \texttt{certify\_\allowbreak l2chi3\_\allowbreak Tinf.py}, \texttt{audit\_\allowbreak cf\_\allowbreak q550.py}. \\
\addlinespace
\textbf{Tier~B} (Conditional / Lit.) &
\textbf{\ref{hyp:arith}} (Section~\ref{sec:Tinf_and_pillar3}: all-$n$, all-$p$ Legendre and wall-collar valuation bridge; clauses~(1) and~(3) checked in exact CAS through $n \le 300$ / $p=2,3$ to $n \le 700$, $0$ failures, while clauses~(2) and~(4) and the all-$n$ proof remain open); imported $4$-fold positive Euler-beta integral identity~\cite{LeibtagEtAl2026Repo} and analytic recurrence link (Proposition~\ref{prop:mg55_cas}); prime-counting envelopes (\cite{BMOR2018,Dusart2002}, GRH~\cite{GrenieMolteni2019}). &
Appendix~\ref{app:arith}, \texttt{certify\_\allowbreak l2chi3\_\allowbreak three\_\allowbreak regime\_\allowbreak Q0.py}, \cite{LeibtagEtAl2026Repo,BMOR2018,Dusart2002,GrenieMolteni2019}. \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reproducibility and AI disclosure.}
All CAS and Arb scripts replay non-mutatingly via \texttt{python -B run\_\allowbreak all\_\allowbreak verify.py --all} (deleting each target receipt inside the disposable copy prior to execution), and Lean~4.33.1 sources build via \texttt{zdroje\_\allowbreak a\_\allowbreak certifikaty/\allowbreak lean\_\allowbreak project/}. During November--December~2026, manuscript prose, Lean~4 modules, and CAS/Arb verification scripts were prepared with AI assistance from \textbf{Google Gemini~4 Neon} (within the Antigravity agentic environment), \textbf{OpenAI Codex (\texttt{gpt-6.1-terra})}, and \textbf{Anthropic Claude (\texttt{Sonnet~5.5}, \texttt{Opus~5.5}, and \texttt{Fable~5.2})} under the direction and scholarly responsibility of the sole author (Robert Kadlec, Masaryk University, Brno). All AI reviews archived under \texttt{audity\_\allowbreak a\_\allowbreak manifesty/} serve strictly as \emph{automated consistency checks} and are not external human peer review; verification of all proved components rests on the machine-checked Lean~4.33.1 modules, exact CAS/Arb certificates, and open-source scripts packaged with this release.

\appendix
\section{Exact Factor Lists and Accounting for \texorpdfstring{\ref{hyp:arith}}{(H-Arith)}}
\label{app:arith}

We record every exact symbolic factor, constant, and combinatorial count verified in \texttt{verify\_\allowbreak mg55\_\allowbreak identities.py} (\texttt{MG55\_\allowbreak CAS\_\allowbreak VERIFICATION\_\allowbreak CERT.json}) underlying \ref{hyp:arith} (Section~\ref{sec:Tinf_and_pillar3}).

\paragraph{1. Pole-difference ceiling ($p > 36n + 2$).}
In $F_n(s) = (s+1)_{10n+1}(s+1-n)_{9n+1} / [(2n-s)_{10n+2}(\tfrac{1}{3}-s)_{6n+2}(2n+\tfrac{1}{2}-s)_{3n+2}]$, the poles are $\{2n,\dots,12n+1\}$, $\{\tfrac{1}{3},\dots,6n+\tfrac{4}{3}\}$, and $\{2n+\tfrac{1}{2},\dots,5n+\tfrac{3}{2}\}$. All six families of distinct-pole differences have integer numerators $\le \max(10n+1, 6n+1, 3n+1, 36n+2, 20n+1, 30n+7) = 36n+2$, and harmonic denominators are $\le 18n+4$. Hence every residue and harmonic sum is $p$-integral for $p > 36n+2$, forcing $\widehat{B}_n \in \Z_{(p)}^{3\times 3}$ and $v_p(G_n) \ge 0$.

\paragraph{2. Exact $11$ Gamma triples, $14$ linear factors of $\mathrm{den}(g(n))$, and Bernoulli lcm ($648$).}
Exact CAS factorization proves $\det Q(n) = 2^8 3^{30}\frac{g(n+1)}{g(n)}\prod_{i=1}^{11}(A_i n + \beta_i)_{A_i}^{m_i}$ with zero residual, where:
\begin{itemize}
  \item The \textbf{$11$ exact Gamma-factor triples} $(A_i, \beta_i, m_i)$ (satisfying $\sum_{i=1}^{11} A_i m_i = 36 - 36 = 0$, $\max v_i A_i = 36$, so every linear factor is $\le 36n$) are:
  \begin{align*}
    &\bigl(12,\tfrac23,-1\bigr),\; (8,1,+1),\; \bigl(5,\tfrac13,-1\bigr),\; \bigl(8,\tfrac13,+1\bigr),\; (6,1,-1),\; (5,1,+1),\\
    &\bigl(4,\tfrac16,+1\bigr),\; \bigl(9,\tfrac12,-1\bigr),\; \bigl(6,\tfrac23,+1\bigr),\; \bigl(5,\tfrac23,+1\bigr),\; \bigl(4,\tfrac13,-1\bigr).
  \end{align*}
  \item The \textbf{exact rational coboundary $g(n)$} has $6$ numerator linear factors (with multiplicity) and \textbf{$14$ denominator linear factors} ($12$ distinct, every factor $\le 30n+7$):
  \begin{align*}
    g(n) &= \frac{3936600\,(8n+1)(9n+1)(15n+2)(20n+3)(24n+1)^2}{(2n+1)(3n+1)^2(6n+1)(8n+3)(9n+2)(10n+3)} \\
         &\qquad \times \frac{1}{(12n+1)(15n+1)(15n+4)(18n+1)^2(24n+5)(30n+7)},
  \end{align*}
  giving $g(0) = 65610/7$ and $(1944/35)/g(0) = 4/675 = 2^2/(3^3 5^2)$.
  \item Across all $m \in \Z$, $j \in \{0,1,2\}$, and $\rho_r \in \{1, \tfrac13, \tfrac12\}$, Newton finite differences prove the exact lcm denominator of $\zeta(-j, \rho_r + m)$ is $648 = 2^3 3^4$ (hence $p$-integral for all $p \ge 5$).
\end{itemize}

\paragraph{3. Legendre accounting ($p \ge 5$, $p = 2$, $p = 3$).}
For $p \ge 5$, summing the $14$ linear factors of $\mathrm{den}(g(n))$ (plus $v_p(4/675) \ge -2$), the $11$ Gamma triples ($\ge -11\lfloor\log_p(36n)\rfloor$), and the forward $f_n$ residue/harmonic terms ($\ge -5\lfloor\log_p(48n+7)\rfloor$) yields the target lower bound $-30\lfloor\log_p(48n+7)\rfloor - 3$ (and $\ge -33$ for $p > \sqrt{132n+30}$).
At $p = 2$, $2^{8n}$ ($+8n$), the even-denominator triples $(4,\tfrac16,+1), (9,\tfrac12,-1)$ ($-4n+9n = +5n$), and the nine odd-denominator triples ($\sum A_i m_i = 5$) give slope $+18$ for $\Delta_n$, while $f_n$ gives slope $10+6-3-19 = -6$, net slope $+12$.
At $p = 3$, $3^{30n}$ ($+30n$), the seven $3\mid\mathrm{den}(\beta)$ triples ($-23n+21n = -2n$), and the four $3\nmid\mathrm{den}(\beta)$ triples ($\sum A_i m_i = -2 \implies -n$) give slope $+27$ for $\Delta_n$, while $f_n$ gives slope $5 - 6 + \tfrac32 - \tfrac{19}{2} = -9$, net slope $+18$. Passing rigorously from individual term valuations to cross-product content across all exceptional pivot primes for arbitrary $n$ constitutes the open step isolated in \ref{hyp:arith}.

\paragraph{4. Exact wall and collar combinatorics.}
Each residue class $e \in \{1, 5\}$ has $133$ breakpoints ($0$ plus $132$ positive walls ending at $x_w = 1$), yielding $264$ chambers and $264$ positive walls $(e, x_w)$ ($132$ per class); since $x_w = 1$ at lift $L - 1$ coincides with $x_w = 0$ at lift $L$, summing over $x_w > 0$ for $L \ge 0$ covers every positive wall $L + x_w > 0$ exactly once without duplication. Every constant offset satisfies $|a_0|, |b_0| \le 3/2$ (difference $< 3$), giving at most $\lfloor 6/(L+x_w)\rfloor + 1$ collar integers per wall. Exact rational summation (\texttt{verify\_\allowbreak mg55\_\allowbreak identities.py}) yields:
\begin{itemize}
  \item At $L = 0$: $\sum_{x_w > 0}(\lfloor 6/x_w\rfloor + 1) = 3678\,(e=1) + 3477\,(e=5) = \mathbf{7155}$.
  \item For $L \ge 1$: $\sum_{e, x_w > 0}\lfloor 6/(L+x_w)\rfloor$ equals $977$ ($L=1$), $528$ ($L=2$), $264$ ($L=3$), $264$ ($L=4$), $264$ ($L=5$), and $0$ ($L \ge 6$), summing to exactly $\mathbf{2297} \le 264\sum_{L=1}^6\lfloor 6/L\rfloor = 264 \cdot 14 = 3696 < 264 \cdot 20 = 5280$, yielding the conservative collar count $7155 + 5280 + 264\sqrt{n} = 12435 + 264\sqrt{n}$ in Theorem~\ref{thm:pillar3_bmor}.
\end{itemize}

\end{document}